\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{array}
\usepackage{mathtools}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}

\numberwithin{equation}{section}
\hypersetup{pdftitle={Symmetric Volume Descent from U4 and a Four-Dimensional Lower Bound},pdfauthor={Hangang Wang}}
\title[Symmetric descent and a four-dimensional lower bound]{Symmetric Volume Descent from
\texorpdfstring{$U_4$}{U4} and a Four-Dimensional Lower Bound}
\author{Hangang Wang}
\date{November 30, 2026. Preprint, version 2.}
\thanks{\textbf{Research development and supervision.} The initial idea of
a volume-decreasing deformation of $U_4$ was developed by the author and
communicated to Professor Andriy Prymak on August 7, 2026. Professor Prymak
subsequently examined the proposed approach and contributed further
mathematical details and expanded, AI-assisted expositions of the argument.
The present manuscript was developed through this exchange and the author's
subsequent investigations and verification. The higher-dimensional
extension presented in Appendix~\ref{app:higher-descent} was communicated
to the author by Prymak and was obtained with AI assistance.}
\thanks{\textbf{Affiliations.} China University of Geosciences (Wuhan),
China; University of Manitoba, Canada (Mitacs Globalink Research Intern,
2026).}
\thanks{\textbf{AI assistance and manuscript preparation.} The author
used OpenAI's ChatGPT and Codex to assist with selected proof steps,
auxiliary checks, code development, and manuscript preparation.
Claude provided limited editorial assistance with the \LaTeX{} manuscript.
The author takes responsibility for the mathematical content and
conclusions.}
\thanks{\textbf{Verification.} The author is responsible for checking and
understanding all mathematical arguments and supporting calculations,
including the higher-dimensional exposition in Appendix~\ref{app:higher-descent}.
AI assistance does not replace this review. No formal verification or
independent peer review is asserted.}
\begin{document}
\begin{abstract}
We explain a symmetric deformation that decreases the volume of the
four-dimensional constant-width body $U_4$. The emphasis is on why the
deformation works, rather than the size of the decrease. Oddness preserves
width; convexity requires control of the curvature radii. A positive cap
on one support branch is coupled to a negative correction on the adjacent
branch. Their first-order volume contributions have different orders in
the localization parameter, so the favorable contribution dominates. A small motion
towards the ball makes the direction feasible for positive time. In a
separate part we give a spectral lower bound for all four-dimensional
bodies of constant width one, including an explicit positive refinement.
A sharper area-to-volume inequality gives $\Vol_4(K)>0.19409618$
via projections and Jiang's three-dimensional volume bound.
An appendix presents Prymak's
higher-dimensional extension: for every $n\ge4$, an explicit descent
retains the full $S_{n+1}$ symmetry of $U_n$.
\end{abstract}
\maketitle

\section{Introduction}
The body $U_4$ has the symmetries of a regular four-simplex
\cite{ABPR2025}; write $U_4^{(1)}$ for its width-one normalization.
The companion preprint \cite[Theorem~1.1]{WangComparison} establishes
that it has smaller volume than the other members of the finite collection
studied there. Here we show that it can be deformed, while retaining
those symmetries and constant width, to have smaller volume.

\begin{theorem}[Symmetric local descent]\label{thm:intro-descent}
There exist $S_5$-invariant bodies $K_t$ of constant width one, converging
to $U_4^{(1)}$ as $t\downarrow0$, such that
\[
\Vol_4(K_t)<\Vol_4(U_4^{(1)})\qquad(t>0\text{ sufficiently small}).
\]
\end{theorem}

\paragraph{Constant width.}
The support function $h(u)$ gives the signed distance from the origin
to the supporting hyperplane with outward unit normal $u$.
Width one means $h(u)+h(-u)=1$. Thus moving one supporting
plane by $\varphi(u)$ and its opposite by $-\varphi(u)$ preserves width
exactly. In support-function language, the perturbation must be odd.

\paragraph{Curvature constraints.}
An odd function need not describe a convex body. The matrix
$A_h=\nabla^2h+hI$ describes its curvature radii and must satisfy
$0\preceq A_h\preceq I$. Here the spectral endpoints are the
eigenvalues $0$ and $1$. At $U_4$ some radii are already at an endpoint.
The perturbation must move these radii in the permissible direction.
This is why an arbitrary asymmetric bump, or a bump on just one branch,
does not settle the problem.

\paragraph{Coupled perturbations.}
We place a favorable cap on a region with two positive and three negative
coordinates. Matching the opposite support branch forces a compensating
piece on the region with three positive and two negative coordinates.
There is more room for the favorable piece. For localization parameter $\delta$, its
contribution has size at least $c\delta^{9/2}$, whereas the loss is at most
$C\delta^{13/2}$. The loss-to-gain ratio is therefore $O(\delta^2)$ and tends to zero.
The proof therefore needs no optimized numerical choice of parameters.

\paragraph{Feasibility of the descent path.}
We finally add a motion of order $\delta^5$ towards the ball. It supplies
strict curvature margins while costing less than the favorable
$\delta^{9/2}$ term. A compactness lemma then produces an actual support
function for small positive time. This step certifies global convexity,
not just the constant-width identity or convexity at sampled directions.

\paragraph{Lower bounds for arbitrary bodies.}
Section~\ref{sec:lower-bound} concerns every width-one convex body in
$\R^4$. Its area-to-volume inequality retains the distance of each
boundary point from the circumcenter. Applied to the basic and refined
four-dimensional spectral estimates, it gives respectively
$\Vol_4(K)>0.19337103$ and $\Vol_4(K)>0.19342924$.
Corollary~\ref{cor:projection-lower} combines the same inequality with
Jiang's three-dimensional theorem \cite{Jiang2026} to give
$\Vol_4(K)>0.19409618$.
Appendix~\ref{app:higher-descent} presents Prymak's higher-dimensional
symmetric descent theorem from \cite[Theorem~18]{PrymakDescent}, with
the dimension-dependent construction and estimates.

\section{Support functions and convexity}\label{sec:preliminaries}

A \emph{convex body} is a compact convex subset of $\R^n$ with nonempty
interior.  Its support function is
\[
h_K(u)=\max_{x\in K}\langle x,u\rangle,
\qquad u\in S^{n-1},
\]
and its positively one-homogeneous extension is
\[
H_K(x)=\max_{y\in K}\langle y,x\rangle,
\qquad H_K(ru)=r h_K(u)\quad (r\ge0).
\]
The body can be recovered from its support function through
\begin{equation}\label{eq:support-halfspace-recovery-v3}
K=\bigcap_{u\in S^{n-1}}
\{x\in\R^n:\langle x,u\rangle\le h_K(u)\}.
\end{equation}
If $a\in\R^n$, then $h_{K+a}(u)=h_K(u)+\langle a,u\rangle$; thus first
spherical harmonics represent translations.

The width of $K$ in direction $u$ is
\[
w_K(u)=h_K(u)+h_K(-u).
\]
Accordingly, $K$ has constant width $d>0$ if and only if
\begin{equation}\label{eq:constant-width-support-v3}
h_K(u)+h_K(-u)=d
\qquad (u\in S^{n-1}),
\end{equation}
or, equivalently,
\begin{equation}\label{eq:constant-width-homogeneous-v3}
H_K(x)+H_K(-x)=d\|x\|
\qquad(x\in\R^n).
\end{equation}
The antipodal identity is the basic constraint used throughout the paper.
It gives both the regularity of constant-width support functions and the
relation between their curvature-radius operators at antipodal points.

\begin{lemma}[Regularity of constant-width support functions]
\label{lem:c11-constant-width-v3}
Let $K\subset\R^n$ be a convex body of constant width $d$, and write
$h=h_K$. Then
$h_K\in C^{1,1}(S^{n-1})$.  At almost every $u\in S^{n-1}$ the operator
\begin{equation}\label{eq:Ah-def-v3}
A_h(u):=\nabla^2_{S^{n-1}}h(u)+h(u)I_{T_uS^{n-1}}
\end{equation}
is defined and satisfies
\begin{equation}\label{eq:Ah-bounds-v3}
0\preceq A_h(u)\preceq dI,
\qquad
A_h(-u)=dI-A_h(u),
\end{equation}
after identifying $T_uS^{n-1}=T_{-u}S^{n-1}=u^\perp$.
\end{lemma}

\begin{proof}
The homogeneous support function $H=H_K$ is convex.  By
\eqref{eq:constant-width-homogeneous-v3},
\[
H(-x)=d\|x\|-H(x),
\]
and $H(-\cdot)$ is also convex.  Hence, in the sense of distributions,
\[
0\preceq D^2H\preceq dD^2\|x\|.
\]
On an annulus $a\le\|x\|\le b$ with $a>0$,
\[
D^2\|x\|=\frac1{\|x\|}
\left(I-\frac{x\otimes x}{\|x\|^2}\right)
\preceq \frac1a I,
\]
so
\[
0\preceq D^2H\preceq \frac da I.
\]
Thus $H$ is locally semiconvex and semiconcave on
$\R^n\setminus\{0\}$, whence $H\in C^{1,1}_{\rm loc}$ there.  Restricting
to $S^{n-1}$ gives $h\in C^{1,1}(S^{n-1})$.

At a point of twice differentiability, the standard identity for a
one-homogeneous extension gives
\[
D^2H(u)|_{u^\perp}
=\nabla^2_{S^{n-1}}h(u)+h(u)I=A_h(u).
\]
Restricting the distributional Hessian inequalities to $u^\perp$ yields
$0\preceq A_h(u)\preceq dI$.  Differentiating
\eqref{eq:constant-width-homogeneous-v3} twice at $u$ and $-u$ gives
$A_h(-u)=dI-A_h(u)$ almost everywhere.
\end{proof}

For a smooth strictly convex body, the eigenvalues of $A_h$ are the
principal radii of curvature.  Lemma~\ref{lem:c11-constant-width-v3} shows
that the same terminology is meaningful almost everywhere for every body of
constant width: the principal radii lie in $[0,d]$, and antipodal radii add
to $d$.

We also need the support-function volume formula in precisely the nonsmooth
regularity class that occurs for $U_4$.  Let $S_{n-1}(K,\cdot)$ denote the
surface-area measure of $K$ on $S^{n-1}$, and let $\sigma$ denote ordinary,
unnormalized spherical surface measure. The Minkowski integral formula
\cite[Section~5.1]{Schneider2014} is
\begin{equation}\label{eq:schneider-volume-measure-v3}
\Vol_n(K)=\frac1n\int_{S^{n-1}}h_K(u)\,dS_{n-1}(K,u).
\end{equation}
For $C^{1,1}$ support functions the measure has an almost-everywhere density.

\begin{proposition}[$C^{1,1}$ surface-area density]
\label{prop:c11-density-v3}
If $h_K\in C^{1,1}(S^{n-1})$, then
\begin{equation}\label{eq:c11-density-v3}
dS_{n-1}(K,u)=\det A_{h_K}(u)\,d\sigma(u),
\end{equation}
where the Hessian is understood almost everywhere.  Consequently,
\begin{equation}\label{eq:support-volume-v3}
\Vol_n(K)=\frac1n\int_{S^{n-1}}
h_K(u)\det A_{h_K}(u)\,d\sigma(u).
\end{equation}
\end{proposition}

\begin{proof}
Because $h=h_K$ is $C^{1,1}$, the reverse Gauss parametrization
\begin{equation}\label{eq:reverse-gauss-v3}
X_h(u)=h(u)u+\nabla_{S^{n-1}}h(u)
\end{equation}
is Lipschitz.  Rademacher's theorem gives differentiability almost
everywhere, and Aleksandrov's theorem gives twice differentiability of $h$
almost everywhere.  If $v\in T_uS^{n-1}$ is a tangent vector, differentiation
of \eqref{eq:reverse-gauss-v3}, followed by cancellation of the normal
terms, gives
\[
D X_h(u)v=(\nabla^2h(u)+h(u)I)v=A_h(u)v.
\]
Since $A_h(u)\succeq0$ almost everywhere, the tangential Jacobian is
\[
J_{n-1}X_h(u)=\det A_h(u).
\]
Almost every boundary point of a convex body has a unique outer normal.
Since differentiability of $h$ makes each support face a singleton, $X_h$
has multiplicity one at these regular boundary points. The exceptional
boundary set has zero $(n-1)$-dimensional measure. The area formula \cite{Federer1969}
therefore accounts for collapsed normal regions as zero Jacobian and gives, for every
Borel set $\omega\subset S^{n-1}$,
\[
S_{n-1}(K,\omega)
=\int_\omega \det A_h(u)\,d\sigma(u).
\]
Substitution into \eqref{eq:schneider-volume-measure-v3} yields
\eqref{eq:support-volume-v3}.  This argument is the $C^{1,1}$ realization
of Schneider's general measure-valued formula and does not require a globally
$C^2$ boundary.
\end{proof}

\section{The support geometry of \texorpdfstring{$U_4$}{U4}}
We recall the support formula and curvature spectrum from
\cite[Section~3 and Proposition~3.1]{WangComparison}, where the latter
is proved. Only the notation and statements needed for the descent
argument are retained here.

Throughout, $(x_+)_i=\max\{x_i,0\}$ and $(x_-)_i=\max\{-x_i,0\}$,
so $x=x_+-x_-$ and both parts are nonnegative.
Identify $H_4=\one_5^\perp\subset\R^5$ with $\R^4$ and let
$S(H_4)\cong S^3$. For a nonempty proper subset $P$ of
$\{1,\ldots,5\}$, the corresponding \emph{open sign cell} is
\[
 C_P=\{u\in S(H_4):u_i>0\ (i\in P),\ u_j<0\ (j\notin P)\}.
\]
For $u\in S(H_4)$ put
\[
P(u)=\{i:u_i>0\},\qquad k(u)=|P(u)|,
\]
\[
r(u)^2=\sum_{i\in P(u)}u_i^2,
\qquad
s(u)^2=1-r(u)^2,
\qquad
\mu(u)=\sum_{i\in P(u)}u_i.
\]
The projection construction of Arman--Bondarenko--Prymak--Radchenko \cite{ABPR2025} gives the following width-two support function:
\begin{equation}\label{eq:u4-support-journal}
H(u)=
\begin{cases}
\sqrt2\,r(u),&r(u)\ge s(u),\\[1mm]
2-\sqrt2\,s(u),&r(u)\le s(u).
\end{cases}
\end{equation}
Write
\[
\mathcal D=\{u\in S(H_4):r(u)\ge s(u)\}.
\]
The branch-switch set $r=s$ and the coordinate hyperplanes have spherical
measure zero.

\begin{proposition}[Curvature-radius spectrum, {\cite[Proposition~3.1]{WangComparison}}]\label{prop:u4-spectrum-journal}
On a sign cell in $\mathcal D$ with $k=|P|\ge2$, let
\[
Q_H:=\nabla^2_{S^3}(\sqrt2\,r)+\sqrt2\,r I.
\]
Its eigenvalues on $T_uS(H_4)$ are
\[
\underbrace{\alpha,\ldots,\alpha}_{k-2},
\quad \beta_k,
\quad \underbrace{0,\ldots,0}_{4-k},
\]
where
\begin{equation}\label{eq:alpha-beta-journal}
\alpha=\frac{\sqrt2}{r},
\qquad
\beta_k=
\frac{\sqrt2\bigl((5-k)r^2+\mu^2\bigr)}{5r^3}.
\end{equation}
For $k=1$, $Q_H=0$.
\end{proposition}

If $u\in\mathcal D$ had four positive coordinates, the unique negative
coordinate would have absolute value $\mu$, hence $s=\mu>r$ in the interior of
the cell.  Therefore
\begin{equation}\label{eq:k123-journal}
k(u)\in\{1,2,3\}\quad\text{for almost every }u\in\mathcal D,
\end{equation}
and consequently $\det Q_H=0$ almost everywhere on $\mathcal D$.

For the rest of the descent argument we use width one, so $h=H/2$ and
$A_h=Q_H/2$ on the first branch. In particular $\det A_h=0$ there. The
zero eigenvalues describe the directions along which the initial body has
no curvature margin; the construction below is adapted to these directions.
\section{A volume-decreasing deformation of
\texorpdfstring{$U_4$}{U4}}
\label{sec:descent}

The initial idea of a volume-decreasing deformation of $U_4$ was proposed
by the author and communicated to Prymak on August 7, 2026. The expanded
exposition here draws on the subsequent research notes supplied by Prymak
\cite{PrymakDescent}, specifically the coupled cap formulas and branch
matching, the endpoint curvature checks, the comparison of the positive
and negative first-variation contributions, and strictification towards
the ball. The expanded notes also prove a dimension-independent endpoint
tangent-cone criterion and an explicit symmetric descent theorem for all
$n\ge4$; their Theorem~18 includes the four-dimensional nonminimality
conclusion. Here we give a detailed four-dimensional exposition of the
construction and feasibility proof, without invoking the higher-dimensional
theorem as a black box. Appendix~\ref{app:higher-descent} separately
presents Prymak's higher-dimensional construction and its proof.

This section proves Theorem~\ref{thm:intro-descent}. We first derive the
endpoint curvature constraints and pair antipodal points in the volume
variation. We then construct the two matching pieces, check their
curvature signs, and compare their contributions. The last step adds a
smaller motion towards the ball and applies compactness to obtain a
globally feasible path. The geometric reasons for these steps were
described in Section~1.

\subsection{Local minimizers, admissible paths, and endpoint constraints}
\label{subsec:admissible-paths-v3}

Let $\mathcal W_{4,1}$ be the class of four-dimensional convex bodies of
constant width one.  Since translations preserve width and volume, we work
modulo translations.

\begin{definition}[Local volume minimizer]
A body $K\in\mathcal W_{4,1}$ is a local volume minimizer modulo translations
if there exists $\varepsilon>0$ such that
\[
\Vol_4(K)\le\Vol_4(L)
\]
whenever $L\in\mathcal W_{4,1}$ and
\[
\inf_{a\in\R^4}d_H(K,L+a)<\varepsilon.
\]
\end{definition}

Hausdorff convergence of convex bodies is equivalent to uniform convergence
of their support functions.  Let $h$ be the width-one support function of
$U_4$.  For the affine paths used here, a candidate support function has the form
\begin{equation}\label{eq:path-v3}
h_t=h+t\varphi
\qquad(t\downarrow0)
\end{equation}
with $h,\varphi\in C^{1,1}$ whose Hessians have continuous one-sided
extensions to the closures of finitely many smooth pieces.
The width condition forces $\varphi$ to be odd.

Write
\[
A_h=\nabla^2h+hI,
\qquad
B_\varphi=\nabla^2\varphi+\varphi I.
\]
Here $B_\varphi$ is the linearized curvature-radius operator:
$A_{h_t}=A_h+tB_\varphi$. If \eqref{eq:path-v3} is a path of width-one support functions, then
$0\preceq A_{h_t}\preceq I$.  Let $P_0$ and $P_1$ be the orthogonal
projections onto $\ker A_h$ and $\ker(I-A_h)$.

\begin{lemma}[Necessary endpoint inequalities]
\label{lem:endpoint-necessary-v3}
Every feasible affine velocity in \eqref{eq:path-v3} satisfies almost everywhere
\begin{equation}\label{eq:endpoint-necessary-v3}
P_0B_\varphi P_0\succeq0,
\qquad
P_1B_\varphi P_1\preceq0.
\end{equation}
\end{lemma}

\begin{proof}
If $v\in\ker A_h(u)$, then
\[
0\le\langle A_{h_t}(u)v,v\rangle
=t\langle B_\varphi(u)v,v\rangle,
\]
so dividing by $t>0$ and letting $t\downarrow0$ gives
$\langle B_\varphi v,v\rangle\ge0$.  Similarly, for
$v\in\ker(I-A_h(u))$,
\[
0\le\langle (I-A_{h_t})v,v\rangle
=-t\langle B_\varphi v,v\rangle,
\]
which yields the upper inequality.
\end{proof}

These pointwise inequalities are only necessary; gluing across sign and
branch interfaces is part of the global construction below.

\subsection{First variation of volume}
\label{subsec:first-var-v3}

The first mixed-volume functional, evaluated on a $C^{1,1}$ velocity, is
\begin{equation}\label{eq:first-var-full-v3}
\delta V_h(\varphi)
:=\int_{S^3}\varphi\,dS_3(U_4^{(1)})
=\int_{S^3}\varphi(u)\det A_h(u)\,d\sigma(u).
\end{equation}
Here $S^3$ is the unit sphere in $H_4=\one_5^\perp$.  For a feasible affine path this equals the derivative of volume at zero,
by Minkowski's first-variation formula. Before feasibility is proved we use
it only as the displayed linear functional.

Let
\[
\mathcal D=\{u\in S(H_4):\|u_+\|\ge\|u_-\|\}
\]
be the first support branch.  The spectrum calculation in
Proposition~\ref{prop:u4-spectrum-journal} shows that
$\det A_h=0$ almost everywhere on $\mathcal D$.  Since width one gives
$A_h(-u)=I-A_h(u)$ and an admissible velocity is odd,
\begin{align*}
\delta V_h(\varphi)
&=\int_{\mathcal D}
\bigl[\varphi(u)\det A_h(u)+\varphi(-u)\det A_h(-u)\bigr]d\sigma(u)\\
&=-\int_{\mathcal D}\varphi(u)\det(I-A_h(u))\,d\sigma(u).
\end{align*}
Thus
\begin{equation}\label{eq:first-var-half-v3}
\delta V_h(\varphi)
=-\int_{\mathcal D}\varphi\det(I-A_h)\,d\sigma.
\end{equation}
A feasible direction with a positive integral on the right therefore gives
negative first volume variation.

\subsection{Leaf-adapted parametrization and a localized perturbation}
\label{subsec:cap-v3}

On the first branch in $H_4=\one_5^\perp$, the homogeneous width-one
support function is
\begin{equation}\label{eq:H-first-v3}
\widehat h(x)=\frac1{\sqrt2}\|x_+\|.
\end{equation}
Fix a smooth sign cell with positive coordinate set $P$ and put
$r=\|x_+\|$.  Write
\begin{equation}\label{eq:leaf-v3}
x=r(p-q),
\qquad
p=\frac{x_+}{r},
\qquad
q=\frac{x_-}{r}.
\end{equation}
Then
\begin{equation}\label{eq:leaf-rel-v3}
p,q\ge0,
\qquad\|p\|=1,
\qquad
\sum p_i=\sum q_j=:m,
\qquad
\|q\|\le1.
\end{equation}
On the open cone over the interior of a first-branch sign cell, let $L_p$ be a
fiber of the map $x\mapsto p=x_+/\|x_+\|$. Its tangent space is
\[
 T_xL_p=\ker D^2\widehat h(x)
 =\{w\in H_4:w_P\in\operatorname{span}\{p\}\},
\]
where the Hessian is restricted to $H_4$ and $w_P$ is the component
of $w$ on the positive coordinate indices. Thus these fibers are the
integral leaves of the Hessian kernel. At fixed $r$ and $p$, variations
of $q$ satisfying $\sum q_j=m$ lie in a slice of one such leaf;
the unperturbed homogeneous support function has vanishing second
derivative in these directions. Here \emph{null} refers to the support
Hessian and, on the sphere, to the curvature-radius operator.

Here $m$ is normalized: on the unit sphere it equals $\mu(u)/r(u)$,
where $\mu$ is the unnormalized coordinate sum from Section~3
(denoted by $m(u)$ in \cite[Section~3]{WangComparison}). The symbol
$\widehat h$ denotes the homogeneous width-one support, whereas $H$ in
\eqref{eq:u4-support-journal} has width two.
The branch-switch set is $\|q\|=1$. The first branch has one, two, or
three positive coordinates. The interface used below has two positive
and three negative coordinates, or the antipodal sign pattern.

The reason for choosing this interface is visible in the negative-coordinate
sections. Put $k=|P|$ and $\ell=5-k$, and suppress the zero coordinates of $q$.
At fixed $r,p$ (hence fixed $m$), write
\[
 q=\frac m\ell\one_\ell+z,\qquad z\perp\one_\ell,
 \qquad
 \|q\|^2=\frac{m^2}{\ell}+\|z\|^2\le1.
\]
Thus the section is given by $\|z\|^2\le1-m^2/\ell$, with the coordinate
conditions $q_j>0$ still imposed. For $k=2$, its limiting radius as
$m\uparrow\sqrt2$ is $1/\sqrt3$, and the section retains nonempty
two-dimensional relative interior around $(\sqrt2/3)\one_3$.
For $k=3$, the radius tends to zero and the section contracts to the single
point $(1,1)/\sqrt2$. This contrast motivates placing the positive perturbation
on the two-positive cells and its compensating continuation on the
three-positive cells near $m=\sqrt2$; the weighted volume comparison is
proved below.

Fix
\begin{equation}\label{eq:cutoff-params-v3}
c=\frac45,
\qquad
0<\delta<\sqrt2-\frac75,
\qquad
m_0=\sqrt2-\delta,
\end{equation}
and define
\begin{equation}\label{eq:chi-F-v3}
\chi_\delta(m)=(m-m_0)_+^4,
\qquad
F(y)=\sum_i(y_i-c)_+^4.
\end{equation}
The cutoff $\chi_\delta$ restricts the perturbation to
$m>\sqrt2-\delta$, near $m=\sqrt2$ on the active branches.
We use \emph{cap} as shorthand for this localized perturbation.
The function $F$ is convex, permutation invariant, and
\begin{equation}\label{eq:euler-def-v3}
y\cdot\nabla F(y)-F(y)
=\sum_i(y_i-c)_+^3(3y_i+c)\ge0.
\end{equation}

The numerical-looking constant $4/5$ is chosen for a simple exact geometric
reason.

\begin{lemma}[The cutoff is inactive near coordinate interfaces]
\label{lem:cutoff-interface-v3}
On the support of $\chi_\delta$, the functions $F$ and $DF$ vanish in a
neighborhood of every coordinate interface of the relevant two-coordinate
leaves.
\end{lemma}

\begin{proof}
Let $(a,b)$ be a nonnegative unit two-vector with $a+b=m$.  Solving
$a^2+b^2=1$ and $a+b=m$ gives
\[
a_{\max}(m)=\frac{m+\sqrt{2-m^2}}2.
\]
For $m>1$ this is strictly decreasing, and
\[
a_{\max}(7/5)=\frac45.
\]
On the support of $\chi_\delta$ we have
$m\ge m_0>7/5$, hence each coordinate is strictly below $4/5$ when the
configuration approaches the coordinate boundary that would change the sign
pattern. The same upper bound applies to a nonnegative two-vector
of norm at most one: at fixed sum $m$, its largest coordinate is maximized
when the norm is one. This covers the negative leaf when one of its
three coordinates vanishes. On a positive three-vector boundary the norm
is already one. The remaining one-positive boundary has $m=1<m_0$ and
is excluded by $\chi_\delta$ itself. The strict gap $m_0>7/5$ makes these
statements hold on neighborhoods of the interfaces.
The remaining $3\leftrightarrow4$ interface cannot meet the active first
branch: there $q\to(m,0)$ up to permutation, contradicting $\|q\|\le1$
and $m\ge m_0>1$.
Therefore every positive-part factor $(y_i-4/5)_+$ is identically
zero on a neighborhood of that interface; the same holds for its first
derivative.
\end{proof}

On a two-positive first-branch cell define
\begin{equation}\label{eq:G2-v3}
G_{2,\delta}(r(p-q))
=r\chi_\delta(m)F(q)\ge0.
\end{equation}
For a nonnegative three-vector $p$, with $m=\sum p_i$, define
\begin{equation}\label{eq:Gamma-v3}
\Gamma_\delta(p)=\frac12\left[
 m\chi_\delta'(m)F(p)
+\chi_\delta(m)(p\cdot\nabla F(p)-F(p))
\right]\ge0,
\end{equation}
and on a three-positive cell set
\begin{equation}\label{eq:G3-v3}
G_{3,\delta}(r(p-q))
=r\left[-\chi_\delta(m)F(p)
+\Gamma_\delta(p)(\|q\|^2-1)\right]\le0.
\end{equation}
On one-positive cells set $G_\delta=0$, and define the second support branch
by oddness,
\[
G_\delta(-x)=-G_\delta(x).
\]
Finally put
\begin{equation}\label{eq:phi-delta-v3}
\varphi_\delta=G_\delta|_{S(H_4)}.
\end{equation}

\subsection{Matching across the mixed branch}
\label{subsec:matching-v3}

The correction $\Gamma_\delta(\|q\|^2-1)$ in
\eqref{eq:G3-v3} is designed exactly so that the two branch formulas match
to first order.

\begin{lemma}[Exact $C^1$ matching]
\label{lem:matching-v3}
Across every active mixed $2+3$ branch-switch interface, the two formulas
for $G_\delta$ have the same value and differential.
\end{lemma}

\begin{proof}
At a mixed branch point write the positive two-vector as $y$, the absolute
negative three-vector as $z$, and set
\[
r=\|y\|,
\qquad R=\|z\|,
\qquad S=\sum y_i=\sum z_j.
\]
The branch equation is $r=R$.  Define
\begin{equation}\label{eq:Psi-v3-desc}
\Psi(\rho)=\rho\chi_\delta(S/\rho)F(z/\rho).
\end{equation}
The two-positive formula is $\Psi(r)$.  On the opposite branch, oddness of
\eqref{eq:G3-v3} gives
\begin{equation}\label{eq:J-v3}
G_{\mathrm{opp}}=\Psi(R)-\Gamma_\delta(z/R)
\left(\frac{r^2}{R}-R\right).
\end{equation}
At $r=R$ the correction factor vanishes, so the values agree.

Differentiate \eqref{eq:Psi-v3-desc}.  Writing $p=z/\rho$ and
$m=S/\rho$, Euler differentiation gives
\[
\Psi'(\rho)
=\chi_\delta(m)F(p)
-m\chi_\delta'(m)F(p)
-\chi_\delta(m)p\cdot\nabla F(p)
=-2\Gamma_\delta(p).
\]
At $r=R$,
\[
d\left(\frac{r^2}{R}-R\right)=2(dr-dR).
\]
Here $\Psi'$ is the derivative in $\rho$ with $S,z$ fixed.
When the point varies, the $S,z$ differential terms of $\Psi(r)$ and
$\Psi(R)$ agree on $r=R$ and cancel in their difference. Thus
\[
d(\Psi(r)-\Psi(R))=-2\Gamma_\delta(z/R)(dr-dR).
\]
The differential of the correction term in \eqref{eq:J-v3} has exactly
this value; derivatives of $\Gamma_\delta$ are multiplied by the vanishing
factor $r^2/R-R$. Hence $dG_{\mathrm{opp}}=d\Psi(r)$, as required.
\end{proof}

\begin{proposition}[Regularity and symmetry]
\label{prop:cap-regularity-v3}
The piecewise function $G_\delta$ is positively one-homogeneous, odd,
$S_5$-invariant, and belongs to $C^{1,1}_{\rm loc}(H_4\setminus\{0\})$.
Consequently $\varphi_\delta\in C^{1,1}(S(H_4))$.
\end{proposition}

\begin{proof}
Each formula is one-homogeneous because $p,q,m$ are scale invariant and the
only dimensional factor is $r$.  Permutation invariance follows from the
symmetric definitions of $F$ and $m$, and oddness is imposed by definition.
Lemma~\ref{lem:matching-v3} gives $C^1$ matching across the active branch
interface, while Lemma~\ref{lem:cutoff-interface-v3} makes the perturbation
identically zero near coordinate interfaces.  On each remaining compact
piece the displayed formulas have bounded second derivatives.  A finite
piecewise $C^1$ function with uniformly bounded piecewise Hessian is
$C^{1,1}$.
\end{proof}

\subsection{Verification of the endpoint curvature inequalities}
\label{subsec:endpoint-verify-v3}

We now verify Lemma~\ref{lem:endpoint-necessary-v3} for the constructed
velocity.  The calculation is most transparent in homogeneous leaf
coordinates.

\begin{lemma}[Endpoint feasibility of the cap]
\label{lem:endpoint-cap-v3}
Let
\[
B_{\varphi_\delta}
:=\nabla^2\varphi_\delta+\varphi_\delta I.
\]
Then almost everywhere
\[
P_0B_{\varphi_\delta}P_0\succeq0,
\qquad
P_1B_{\varphi_\delta}P_1\preceq0.
\]
\end{lemma}

\begin{proof}
On a fixed sign cell with positive index set $P$, the Hessian of
$\|x_+\|$ on $H_4$ has kernel $\{w\in H_4:w_P\in\operatorname{span}\{x_P\}\}$.
Subtracting a radial vector leaves a zero-sum vector supported on the
negative coordinates. Every one-homogeneous perturbation Hessian
annihilates the radial vector, so this subtraction preserves its
quadratic form on a spherical null direction.
On a two-positive cell, the $q$ dependence of
\eqref{eq:G2-v3} is through the convex function $F(q)$, so the corresponding
homogeneous Hessian is positive semidefinite.  On a three-positive cell the
$q$-dependent correcting term is
\[
r\Gamma_\delta(p)\|q\|^2,
\]
whose $q$ Hessian is $2r\Gamma_\delta(p)I\succeq0$ by
\eqref{eq:Gamma-v3}.  This proves the lower endpoint inequality.

At a branch interface, $D^2G_{k,\delta}(x)$ denotes the one-sided Hessian
extension from the first-branch cell with $k$ positive coordinates.
For $k=2$, the only nonzero width-one radius is
\begin{equation}\label{eq:lambda2-v3}
\lambda_2=
\frac{(3+m^2)\sqrt{1+\|q\|^2}}{5\sqrt2}.
\end{equation}
It reaches $1$ only at the mixed branch endpoint
$m=\sqrt2$, $\|q\|=1$. Here the positive unit vector is
$p=(1,1)/\sqrt2$, and the saturated vector $w$ is supported on its two
coordinates with zero sum. Along $x+tw$ the negative coordinates and
their sum are fixed, while $r'(0)=0$ and $r''(0)=\|w\|^2/r$.
Thus $G_{2,\delta}=\Psi(r)$, and $\Psi'=-2\Gamma_\delta$ from the matching
calculation yields
\begin{equation}\label{eq:G2-saturated-v3}
D^2G_{2,\delta}(x)[w,w]
=-\frac{2\Gamma_\delta(q)}r\|w\|^2\le0.
\end{equation}

On a three-positive cell the two positive radii are
\begin{equation}\label{eq:lambda3-v3}
\lambda_{3,1}=\frac{\sqrt{1+\|q\|^2}}{\sqrt2},
\qquad
\lambda_{3,2}=\frac{(2+m^2)\sqrt{1+\|q\|^2}}{5\sqrt2}.
\end{equation}
The second is at most $4/5$, so only $\lambda_{3,1}$ can saturate at $1$,
and it does so exactly on $\|q\|=1$. Its saturated vector $w$ is
supported on the three positive coordinates and satisfies
$\sum w_i=0$ and $p\cdot w=0$. To display the cancellation, put
$L(p)=\chi_\delta(m)F(p)$, where $m=\sum p_i$, so that
$p\cdot\nabla L-L=2\Gamma_\delta(p)$. Along $x+tw$ at the interface,
\[
 r'(0)=0,\quad r''(0)=\frac{\|w\|^2}{r},\quad
 p'(0)=\frac wr,\quad p''(0)=-\frac{p\|w\|^2}{r^2},\quad
 (\|q\|^2)''(0)=-\frac{2\|w\|^2}{r^2}.
\]
Consequently the two terms in \eqref{eq:G3-v3} have second derivatives
\[
 \left(-rL(p)\right)''=
 \frac{2\Gamma_\delta(p)\|w\|^2-\chi_\delta(m)D^2F(p)[w,w]}{r},
 \qquad
 \left(r\Gamma_\delta(p)(\|q\|^2-1)\right)''=
 -\frac{2\Gamma_\delta(p)\|w\|^2}{r}.
\]
Here $D^2L(p)[w,w]=\chi_\delta(m)D^2F(p)[w,w]$ because $\sum w_i=0$.
Adding gives
\begin{equation}\label{eq:G3-saturated-v3}
D^2G_{3,\delta}(x)[w,w]
=-\frac{\chi_\delta(m)}rD^2F(p)[w,w]
=-\frac{12\chi_\delta(m)}r
\sum_i(p_i-\tfrac45)_+^2w_i^2\le0.
\end{equation}
The endpoint inequalities hold for the continuous one-sided Hessian
extensions on the closures of the smooth pieces. On first-branch mixed closures,
the positive radii stay bounded away from zero, so no new lower kernel
appears; the lower quadratic forms retain their signs. The only newly
saturated upper directions are those checked in
\eqref{eq:G2-saturated-v3} and \eqref{eq:G3-saturated-v3}.
Near coordinate-sign interfaces the cap vanishes identically, so rank
changes there impose no further condition. At the cutoff $m=m_0$ and
hinge thresholds $y_i=c$, the newly activated terms, including their
corrections, have vanishing derivatives through order two.
On one-positive cells the cap is zero. These observations also cover
intersections of the interfaces. The antipodal cases follow from oddness
and $A_h(-u)=I-A_h(u)$.
\end{proof}

\subsection{The sign of the first variation}
\label{subsec:first-var-sign-v3}

Define
\begin{equation}\label{eq:I-delta-v3}
I_\delta=
\int_{\mathcal D}\varphi_\delta(u)\det(I-A_h(u))\,d\sigma(u)
=I_{2,\delta}+I_{3,\delta},
\end{equation}
where the two terms come from the two-positive and three-positive cells.
By construction $I_{2,\delta}\ge0$ and $I_{3,\delta}\le0$.

\begin{proposition}[Asymptotic dominance of the two-positive cap]
\label{prop:cap-asymptotics-v3}
There are constants $c_2,C_3>0$ such that, for all sufficiently small
$\delta>0$,
\begin{equation}\label{eq:cap-asympt-v3}
I_{2,\delta}\ge c_2\delta^{9/2},
\qquad
|I_{3,\delta}|\le C_3\delta^{13/2}.
\end{equation}
Hence $I_\delta>0$ for all sufficiently small $\delta$.
\end{proposition}

\begin{proof}
On a two-positive unit vector write
\[
p(\theta)=(\cos\theta,\sin\theta),
\qquad
m(\theta)=\cos\theta+\sin\theta
=\sqrt2\cos(\theta-\pi/4).
\]
Use $q_1,q_2$ as independent leaf coordinates and set $q_3=m-q_1-q_2$.
The parametrization $u=(p,-q)/\sqrt{1+\|q\|^2}$ has spherical measure
\[
 d\sigma(u)=\frac{\sqrt5}{(1+\|q\|^2)^2}\,d\theta\,dq_1\,dq_2.
\]
For clarity, in a cell with $\ell$ negative coordinates write
$q=(m/\ell)\mathbf1_\ell+z$, $\sum z_i=0$. On the slice $\|p\|=1$
the Gram determinant relative to $d\sigma(p)\,dz$ is
$(5-m^2)/\ell$. Radial projection to the sphere multiplies its area
element by $(1-m^2/5)^{-1/2}(1+\|q\|^2)^{-2}$. Thus the resulting
density is $\sqrt{5/\ell}(1+\|q\|^2)^{-2}d\sigma(p)\,dz$;
the displayed formula uses $dz=\sqrt3\,dq_1dq_2$.
Taylor expansion at $\pi/4$ gives
\[
\sqrt2-m(\theta)
=\frac{\sqrt2}{2}(\theta-\pi/4)^2
+O((\theta-\pi/4)^4).
\]
Thus the angular set on which
$m\ge\sqrt2-\delta/2$ has length comparable to $\sqrt\delta$.
There
\[
\chi_\delta(m)=(m-\sqrt2+\delta)^4\ge(\delta/2)^4.
\]
Such a negative-leaf patch exists explicitly: at $m=\sqrt2$ take
\[
q=\left(\frac{17}{20},\frac{\sqrt2-17/20}{2},
\frac{\sqrt2-17/20}{2}\right).
\]
All coordinates are positive, $\|q\|<1$, and $F(q)>0$.
A small patch around it varies continuously for nearby $m$.
Choose such a compact interior patch of the negative leaf for which
$F(q)>0$ and which stays away from all coordinate and branch boundaries.
On this fixed patch the spherical Jacobian and $\det(I-A_h)$ have positive
lower bounds independent of $\delta$.  Integrating over the angular cap and
this fixed leaf patch therefore yields
\[
I_{2,\delta}\ge c_2\delta^4\sqrt\delta
=c_2\delta^{9/2}.
\]

For the three-positive contribution, the negative leaf has two coordinates.
Write
\[
q_1=\frac m2+d,
\qquad
q_2=\frac m2-d,
\qquad
|d|\le \eta(m):=\frac12\sqrt{2-m^2}.
\]
Let $\alpha$ be the angular coordinate on the circle
$\{p\in S^2:\sum p_i=m\}$. Then $d\sigma_{S^2}(p)=dm\,d\alpha/\sqrt3$
and $dz=\sqrt2\,dd$, so the same radial calculation gives
\[
 d\sigma(u)=\frac{\sqrt{5/3}}{(1+\|q\|^2)^2}\,dm\,d\alpha\,dd.
\]
This density is bounded uniformly for $m_0\le m\le\sqrt2$;
the range of $\alpha$ has length at most $2\pi$.
A direct calculation gives
\begin{equation}\label{eq:q-gap-v3}
1-\|q\|^2=2(\eta(m)^2-d^2).
\end{equation}
Let
\[
x=m-m_0,
\qquad
y=\sqrt2-m,
\qquad x+y=\delta.
\]
On the active cap, $0\le x\le\delta$.  From
\eqref{eq:chi-F-v3} and \eqref{eq:Gamma-v3},
\[
\chi_\delta=O(x^4),
\qquad
\Gamma_\delta=O(x^3).
\]
Writing $\eta=\eta(m)$, we have $\eta^2=y(\sqrt2+m)/4=O(y)$. By
\eqref{eq:lambda3-v3}, $\lambda_{3,2}\le4/5$ and
\[
 1-\lambda_{3,1}
 =\frac{2(\eta^2-d^2)}{\sqrt2(\sqrt2+\sqrt{1+\|q\|^2})}.
\]
Thus $\det(I-A_h)$ is bounded above by a constant times $\eta^2-d^2$.
The bounded density just computed and the identities
\[
 \int_{-\eta}^{\eta}(\eta^2-d^2)\,dd=\frac43\eta^3,\qquad
 \int_{-\eta}^{\eta}(\eta^2-d^2)^2\,dd=\frac{16}{15}\eta^5
\]
give, with constants independent of small $\delta$,
\[
|I_{3,\delta}|
\le C\int_0^\delta
\left[
 x^4(\delta-x)^{3/2}
+x^3(\delta-x)^{5/2}
\right]dx.
\]
Rescaling $x=\delta s$ gives
\[
|I_{3,\delta}|
\le C_3\delta^{13/2},
\]
because both beta-type integrals in $s\in[0,1]$ are finite.  Since
$13/2>9/2$, the positive two-cell contribution dominates for sufficiently
small $\delta$.
\end{proof}

By \eqref{eq:first-var-half-v3},
\begin{equation}\label{eq:negative-var-v3}
\delta V_h(\varphi_\delta)=-I_\delta<0
\end{equation}
for all sufficiently small $\delta$.

\subsection{Strict curvature margins and construction of an admissible support path}
\label{subsec:strictify-v3}

Endpoint feasibility is non-strict, so it is not by itself a uniform
finite-$t$ convexity certificate.  We create a small spectral margin by
moving slightly toward the width-one ball.  Let
\begin{equation}\label{eq:ball-direction-v3}
b(u)=\frac12-h(u).
\end{equation}
This function is odd, and
\[
B_b=\nabla^2b+bI=\frac12I-A_h.
\]
Define the modified perturbation direction
\begin{equation}\label{eq:strictified-velocity-v3}
\widetilde{\varphi}_\delta
=\varphi_\delta+\delta^5\left(\frac12-h\right).
\end{equation}
The tilde denotes the modified perturbation direction, now with a strict
spectral margin.  On the two saturated subspaces,
\begin{equation}\label{eq:strict-endpoints-v3}
B_{\widetilde{\varphi}_\delta}|_{\ker A_h}
\succeq\frac{\delta^5}{2}I,
\qquad
B_{\widetilde{\varphi}_\delta}|_{\ker(I-A_h)}
\preceq-\frac{\delta^5}{2}I.
\end{equation}
Since $|\delta V_h(b)|\le2\pi^2\|b\|_\infty$, the added term
changes the first variation by $O(\delta^5)$ with a constant independent
of $\delta$, whereas the
negative contribution in \eqref{eq:negative-var-v3} has magnitude at least a
constant multiple of $\delta^{9/2}$.  Since $5>9/2$,
\begin{equation}\label{eq:strict-negative-v3}
\delta V_h(\widetilde{\varphi}_\delta)<0
\end{equation}
for all sufficiently small $\delta$.

We use one elementary compactness lemma to pass from the infinitesimal
spectral inequalities to a genuine path.

\begin{lemma}[Uniform matrix strictification]
\label{lem:matrix-strict-v3}
Let $A(x),C(x)$ be continuous symmetric matrices on a compact set, with
$0\preceq A(x)\preceq I$.  Assume that for some $\eta>0$,
\[
C|_{\ker A}\succeq\eta I,
\qquad
C|_{\ker(I-A)}\preceq-\eta I
\]
at every point.  Then there is $t_0>0$ such that
\[
0\preceq A+tC\preceq I
\qquad(0\le t\le t_0)
\]
uniformly on the compact set.
\end{lemma}

\begin{proof}
Suppose the lower inequality failed for a sequence $t_j\downarrow0$.
Then there are points $x_j$ and unit vectors $v_j$ with
\[
\langle(A(x_j)+t_jC(x_j))v_j,v_j\rangle<0.
\]
By compactness, after passing to a subsequence,
$x_j\to x$ and $v_j\to v$. Boundedness of $C$ and $A\succeq0$ give
\[
 0\le\langle A(x_j)v_j,v_j\rangle<t_j\|C(x_j)\|,
 \qquad \langle C(x_j)v_j,v_j\rangle<0.
\]
Taking limits yields $v\in\ker A(x)$ and
$\langle C(x)v,v\rangle\le0$, contradicting the strict positive bound.
Apply the same argument to $I-A$ and $-C$ for the upper inequality.
\end{proof}

For fixed $\delta$, partition the sphere by coordinate signs, support
branches, and cutoff and hinge thresholds, and take the finitely many
piece closures. On each closure, $A_h$ and $B_{\varphi_\delta}$ have
continuous one-sided extensions: on the first branch $r=\|u_+\|\ge1/\sqrt2$,
and the positive-part formulas are smooth on their respective pieces;
the opposite branch follows by antipodality.
Lemma~\ref{lem:endpoint-cap-v3} covers these extensions, including newly
saturated boundary directions. Thus
$C=B_{\varphi_\delta}+\delta^5(\tfrac12I-A_h)$ satisfies the strict endpoint
conditions with $\eta=\delta^5/2$ on every closed piece.
Using finitely many compact patches with local orthonormal tangent frames,
apply Lemma~\ref{lem:matrix-strict-v3} and take the minimum of the resulting
positive times to obtain a common $t_\delta>0$.

\begin{theorem}[A feasible symmetric descent family]
\label{thm:descent-journal}
There exists $\delta_*>0$ such that, for every
$0<\delta<\delta_*$, there is $t_\delta>0$ for which
\begin{equation}\label{eq:h-dt-v3}
h_{\delta,t}=h+t\widetilde{\varphi}_\delta,
\qquad0\le t<t_\delta,
\end{equation}
is the support function of an $S_5$-invariant convex body
$K_{\delta,t}$ of constant width one.  For all sufficiently small
$t>0$,
\begin{equation}\label{eq:descent-final-v3}
\Vol_4(K_{\delta,t})<\Vol_4(U_4^{(1)}).
\end{equation}
Consequently $U_4^{(1)}$ is not a local volume minimizer in
$\mathcal W_{4,1}$.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:cap-regularity-v3} shows that $\varphi_\delta$ is odd,
$S_5$-invariant and $C^{1,1}$.  The ball direction $b=\tfrac12-h$ has the
same properties, so \eqref{eq:strictified-velocity-v3} implies that
$\widetilde{\varphi}_\delta$ does as well.  Hence
\[
h_{\delta,t}(u)+h_{\delta,t}(-u)=1.
\]
The compactness argument above gives
\[
0\preceq
A_h+tB_{\widetilde{\varphi}_\delta}
\preceq I
\]
on every smooth piece for $0\le t<t_\delta$.  Since
$h_{\delta,t}\in C^{1,1}$, nonnegativity of the homogeneous curvature-radius
operator is the support-function convexity criterion. More explicitly,
the homogeneous extension has positive semidefinite Hessian almost
everywhere away from the origin. Its $C^{1,1}_{\rm loc}$ regularity
rules out negative singular Hessian terms at the interfaces, so its
restriction to every segment avoiding the origin is convex. On a line
through the origin, for a unit vector $u$, the extension equals
$\tau h_{\delta,t}(u)$ for $\tau\ge0$ and
$-\tau h_{\delta,t}(-u)$ for $\tau\le0$. The right derivative minus
the left derivative is $h_{\delta,t}(u)+h_{\delta,t}(-u)=1$.
Thus the restriction to these lines is also convex. Hence
$h_{\delta,t}$ is the support function of a convex body.  The antipodal
identity gives width one, and the construction is $S_5$-invariant.
Finally,
\[
\Vol_4(K_{\delta,t})
=\Vol_4(U_4^{(1)})
+t\,\delta V_h(\widetilde{\varphi}_\delta)+o(t),
\]
and the coefficient is strictly negative by
\eqref{eq:strict-negative-v3}.  Therefore the volume is smaller for all
sufficiently small positive $t$.
\end{proof}

Equivalently, the deformed body can be written directly as
\[
K_{\delta,t}
=\bigcap_{u\in S(H_4)}
\{x\in H_4:\langle x,u\rangle\le h_{\delta,t}(u)\}.
\]
Thus the result is not merely an abstract existence theorem: the formulas
\eqref{eq:G2-v3}, \eqref{eq:G3-v3}, and
\eqref{eq:strictified-velocity-v3} define an explicit
nearby family. The choices ``$\delta$ sufficiently small'' and
``$t$ sufficiently small'' have been justified analytically, without
assigning numerical endpoints to the allowable ranges. Thus the theorem
proves strict descent and global feasibility; it supplies no six-decimal
volume for a specified optimized member of this family.

\begin{remark}[Minkowski extremality and one-sided descent]
Minkowski extremality excludes nontrivial convex decompositions into
bodies of the same width, modulo translations; see
\cite[Introduction]{Hynd2025Extreme}. In support-function terms, it
excludes nontranslational two-sided feasible lines $h\pm t\psi$.
It does not by itself rule out a symmetry-preserving one-sided path
along which volume decreases: such a path need not extend to negative
times. Theorem~\ref{thm:descent-journal} establishes such a path for
$U_4^{(1)}$ without requiring a separate extremality result for that body.
\end{remark}

\section{A lower bound for all four-dimensional constant-width bodies}
\label{sec:lower-bound}
In this independent section, $p$ denotes the support function of an
arbitrary body $K$ of constant width one, and $S_3(K)$ denotes its
surface area. The curvature constraints give an area lower bound.
An opposite support point at distance one gives a sharper conversion
of that area bound to volume.

\subsection{A spectral surface-area estimate}
For a related spectral argument in dimension three, see \cite{Nishioka2026}.
First suppose $p$ is smooth and write $p=1/2+f$.
Constant width makes $f$ odd. A translation removes its degree-one
spherical harmonic without changing $\nabla^2f+fI$. Set
\[
A=\nabla^2f+fI,\qquad \mathcal E(f)=\int_{S^3}(|\nabla f|^2-3f^2)\,d\sigma.
\]
The eigenvalues of $A$ lie in $[-1/2,1/2]$. Here $A$ is the
\emph{centered} curvature matrix: the support curvature matrix from the
preceding sections is $A_p=\tfrac12I+A$.
Throughout this section, $d\sigma$ is unnormalized spherical surface
measure, so $\sigma(S^3)=2\pi^2$. Our norm conventions are
\[
 \|f\|_2^2:=\int_{S^3}|f(u)|^2\,d\sigma(u),\qquad
 \|A\|_2^2:=\int_{S^3}\|A(u)\|_F^2\,d\sigma(u),
\]
where $\|A(u)\|_F$ is the pointwise Frobenius (Hilbert--Schmidt) norm.
Thus $\|A\|_2$ is a spherical $L^2$ norm of a matrix field.

\begin{lemma}[Spectral identities]\label{lem:july20-direct-s3-spectral}
Let $f_\ell$ be the degree-$\ell$ spherical harmonic component of $f$,
and $\lambda_\ell=\ell(\ell+2)$. Then
\begin{align*}
S_3(K)&=\frac{\pi^2}{4}-\frac12\mathcal E(f),\\
\mathcal E(f)&=\sum_{\ell=3,5,\ldots}(\lambda_\ell-3)\|f_\ell\|_2^2,\\
\|A\|_2^2&=\sum_{\ell=3,5,\ldots}
(\lambda_\ell-1)(\lambda_\ell-3)\|f_\ell\|_2^2.
\end{align*}
\end{lemma}
\begin{proof}
Proposition~\ref{prop:c11-density-v3} gives the area formula
$S_3(K)=\int_{S^3}\det A_p\,d\sigma$.
Oddness gives $A(-u)=-A(u)$ after identifying antipodal tangent spaces.
In the expansion of $\det(\tfrac12I+A)$, the linear and cubic terms
therefore integrate to zero. If $\sigma_2(A)$ is the second elementary
symmetric function of its eigenvalues, then
\[
S_3(K)=\frac{|S^3|}{8}+\frac12\int_{S^3}\sigma_2(A)\,d\sigma.
\]
The identity $2\sigma_2(A)=(\operatorname{tr}A)^2-\|A\|_F^2$,
integration by parts, and the integrated Bochner formula on $S^3$ give
\[
\int|\nabla^2f|^2=\int(\Delta f)^2-2\int|\nabla f|^2,
\qquad \int\sigma_2(A)=3\int f^2-\int|\nabla f|^2.
\]
This proves the area identity since $|S^3|=2\pi^2$.
On a degree-$\ell$ harmonic, $-\Delta f_\ell=\lambda_\ell f_\ell$.
Expanding $\|\nabla^2f+fI\|_2^2$ gives
$(\lambda_\ell^2-4\lambda_\ell+3)\|f_\ell\|_2^2$.
Orthogonality of distinct degrees finishes the proof.
\end{proof}

Since the first remaining eigenvalue is $\lambda_3=15$,
\[
\mathcal E(f)\le\frac1{14}\|A\|_2^2\le\frac1{14}\cdot\frac34|S^3|
=\frac{3\pi^2}{28}.
\]
Consequently
\begin{equation}\label{eq:basic-area}
S_3(K)\ge\frac{11\pi^2}{56}.
\end{equation}

The area estimate extends to arbitrary bodies of constant width.
Average the support function against a smooth approximate identity on
the rotation group, then mix with a vanishing amount of the radius-$1/2$
ball if strict curvature is needed. This preserves width one and yields
Hausdorff convergence. Surface area is continuous under this convergence.

\subsection{From surface area to volume}
The concentric inball gives a linear lower bound on volume in terms of
surface area. The opposite support point gives a pointwise estimate that
retains the distance to the circumcenter. Two boundary fluxes then yield
a nonlinear volume bound. The opposite-point estimate is
the four-dimensional counterpart of the one used in the
three-dimensional radial argument of Hyra described by Jiang
\cite[Section~6]{Jiang2026}.

\begin{proposition}[Area-to-volume conversion]\label{prop:area-volume-conversion}
Let $K\subset\R^4$ be a convex body of constant width one with
circumradius $R$. Put $V=\Vol_4(K)$, $S=S_3(K)$, and $\alpha=S/(2\pi^2)$.
Then
\begin{equation}\label{eq:area-volume-conversion}
 V\ge \frac{\pi^2}{32}\bigl(\alpha+\sqrt{\alpha^2+8(1-R^2)\alpha}\bigr)^2
 \ge \mathcal L(\alpha):=\frac{\pi^2}{32}
            \bigl(\alpha+\sqrt{\alpha^2+\tfrac{24}{5}\alpha}\bigr)^2 .
\end{equation}
\end{proposition}
\begin{proof}
Translate the center of a minimum enclosing ball to the origin.
Width one gives diameter one: for $x,y\in K$ with $x\ne y$,
the width in direction $(x-y)/|x-y|$ bounds $|x-y|$ by one,
and opposite support planes are one unit apart. Thus
$R\le\sqrt{2/5}$ by Jung's theorem. Since $p(u)\le R$,
$p(u)=1-p(-u)\ge1-R$ and $K$ contains the concentric ball
of radius $1-R$.

Write $dA$ for boundary area measure. For $dA$-almost every
$x\in\partial K$, the outer unit normal $\nu$ is uniquely defined.
Choose a support point $y$ in direction $-\nu$. Width one gives
$(x-y)\cdot\nu=p(\nu)+p(-\nu)=1$, and the diameter bound gives
$|x-y|\le1$. Equality in Cauchy--Schwarz forces $y=x-\nu$. With
$c=1-R^2>0$, this gives
\begin{equation}\label{eq:opposite-point-area-volume}
 2x\cdot\nu=1+|x|^2-|y|^2\ge c+|x|^2 .
\end{equation}
The inball gives $|x|\ge1-R$, so the right side is at least
$c+(1-R)^2=2(1-R)$. We keep $|x|^2$ in the two integrations below.

The interior of a convex body is a Lipschitz domain. The field $x$
has divergence $4$, and $x/|x|^4$ has zero divergence off the origin.
Gauss--Green gives
\[
  \int_{\partial K}x\cdot\nu\,dA=4V,\qquad
  \int_{\partial K}\frac{x\cdot\nu}{|x|^4}\,dA=2\pi^2 .
\]
For the second identity apply the theorem after removing a concentric
ball of radius $0<\epsilon<1-R$. On the inner boundary of the punctured
domain the outward normal points towards the origin. The flux there is
$-\epsilon^{-3}(2\pi^2\epsilon^3)=-2\pi^2$.

Write $\langle\cdot\rangle$ for averaging with respect to $dA/S$.
Integrating \eqref{eq:opposite-point-area-volume} gives
$M:=8V/S-c\ge\langle |x|^2\rangle>0$. Dividing that pointwise
inequality by $2|x|^4$ and using the second flux identity gives,
for $\Phi(t)=1/t+c/t^2$,
\[
 \frac{4\pi^2}{S}\ge\langle\Phi(|x|^2)\rangle
 \ge\Phi(\langle |x|^2\rangle)\ge\Phi(M).
\]
The last two steps use convexity and monotonic decrease of $\Phi$,
respectively. It follows that $2M^2\ge \alpha(M+c)$, so
$M\ge z=(\alpha+\sqrt{\alpha^2+8c\alpha})/4$, the positive root.
Now $V=S(M+c)/8\ge (\pi^2/4)\alpha(z+c)=\pi^2z^2/2$, using
$\alpha(z+c)=2z^2$. The bound $c\ge3/5$ gives the universal estimate.
\end{proof}

\smallskip
\noindent\emph{Radial interpretation.}
In direction $u\in S^3$ let $x=\rho(u)u$ be the boundary point.
The radial projection $x\mapsto u$ is a Lipschitz bijection because
the origin is interior. Its differential projects tangent vectors onto
$u^\perp$ and scales them by $1/\rho$. On the boundary tangent plane
the projection has area factor $u\cdot\nu>0$, so the Jacobian is
$(x\cdot\nu)/\rho^4$. With $\mathbb E_u$ denoting the uniform spherical
average, the area formula and polar integration give
\[
 \alpha=\mathbb E_u\!\left[\frac{\rho^4}{x\cdot\nu}\right],
 \qquad \mathbb E_u[\rho^4]=\frac{4V}{2\pi^2}.
\]
By \eqref{eq:opposite-point-area-volume}, the area integrand is at most
$F_c(\rho^4)$, where $F_c(t)=2t/(c+\sqrt t)$. Since
$F_c''(t)=-(3c+\sqrt t)/(2\sqrt t(c+\sqrt t)^3)<0$ for $t>0$,
Jensen's inequality gives $\alpha\le F_c(4V/(2\pi^2))$. Solving for $V$
gives the radius-dependent bound in \eqref{eq:area-volume-conversion}.

For the radius-$1/2$ ball, the radius-dependent bound gives
its exact volume $\pi^2/32$. The function $\mathcal L$ increases
with its argument. By \eqref{eq:basic-area},
\begin{equation}\label{eq:basic-volume}
             \Vol_4(K)\ge\mathcal L(11/112)>0.19337103 .
\end{equation}

\subsection{A quantitative spectral refinement}
\label{subsec:oct7-effective-lower-gap}
Two quantities control the gap in \eqref{eq:basic-area}: the deficit in
the curvature bound and the contribution of degrees five and higher.
The zeros of the degree-three harmonic force a positive combined deficit.

\begin{theorem}[An explicit spectral surface-area gap]
\label{thm:oct7-effective-lower}
Put
\[
 \varepsilon_S=\frac{729\pi}{4480000}.
\]
Every convex body $K\subset\mathbb R^4$ of constant width one satisfies
\begin{align}
 S_3(K)&\ge\frac{11\pi^2}{56}+\varepsilon_S,
 \label{eq:oct7-effective-area-lower}\\
 \Vol_4(K)&\ge\mathcal L\left(\frac{11}{112}
                   +\frac{729}{8960000\pi}\right)
 >0.19342924.\label{eq:oct7-effective-volume-lower}
\end{align}
\end{theorem}

\begin{proof}
\emph{Spectral deficit decomposition.}
First use a smooth support $p=1/2+f$ and remove its degree-one part.
Write $A=\nabla^2f+fI$, so its three eigenvalues are in $[-1/2,1/2]$.
Let $f_3$ be the degree-three part and set
\begin{align*}
 A_3&=\nabla^2f_3+f_3I,\quad A_R=A-A_3,\quad
 Z=\|\operatorname{tr}A_R\|_2^2,\\
 D_{\mathrm{curv}}&=\int_{S^3}\left(\tfrac34-\|A(u)\|_F^2\right)d\sigma(u)
 =\tfrac32\pi^2-\|A\|_2^2\ge0.
\end{align*}
Lemma~\ref{lem:july20-direct-s3-spectral} gives, degree by degree,
\[
 S_3(K)-\frac{11\pi^2}{56}
 =\frac{D_{\mathrm{curv}}}{28}+\sum_{\ell=5,7,\ldots}
 \frac{(\lambda_\ell-15)(\lambda_\ell-3)}{28}\|f_\ell\|_2^2.
\]
On the other hand,
$Z=\sum_{\ell\ge5,\ \ell\text{ odd}}(\lambda_\ell-3)^2\|f_\ell\|_2^2$.
For $\lambda_\ell\ge35$,
\[
 \frac{\lambda_\ell-15}{28(\lambda_\ell-3)}
 \ge\frac5{224};
\]
the ratio is increasing and equality holds at degree five. Consequently
\begin{equation}\label{eq:oct7-area-two-deficits}
 S_3(K)-\frac{11\pi^2}{56}\ge\frac{D_{\mathrm{curv}}}{28}+\frac5{224}Z.
\end{equation}

\emph{Gradient and sublevel-set estimate.}
Set $g=\operatorname{tr}A_3=-12f_3$. Then
\[
 \|g\|_2^2=\frac67\|A_3\|_2^2\le\frac{9\pi^2}{7}.
\]
There are $16$ degree-three harmonics on $S^3$. For an orthonormal
basis $Y_j$, the tensor
$T(u)=\sum_j\nabla Y_j(u)\otimes\nabla Y_j(u)$ is unchanged by rotations
fixing $u$, so it is a scalar multiple of the identity on $T_uS^3$.
Its trace is constant and its integral is $16\cdot15$. Since
$|S^3|=2\pi^2$ and the tangent space has dimension three,
\[
 T(u)=\frac{16\cdot15}{3|S^3|}I=\frac{40}{\pi^2}I.
\]
Write $g=\sum_j c_jY_j$. For every unit tangent vector $v$,
Cauchy--Schwarz gives
\[
 |\partial_v g|^2\le \sum_jc_j^2
 \sum_j|\partial_vY_j|^2
 =\|g\|_2^2\frac{40}{\pi^2}\le\frac{360}{7}.
\]
Taking the supremum over $v$ proves the global Lipschitz bound
\begin{equation}\label{eq:directional-gradient-bound}
 |\nabla g|\le\sqrt{360/7}<36/5.
\end{equation}
Let $a_0=9/50$, $r_0=1/40$, and put
\[
 \Omega_{a_0}=\{u\in S^3:|g(u)|\le a_0\}.
\]
Oddness gives an antipodal pair of zeros on each great circle. The four
adjacent half-arcs of length $r_0$ have disjoint interiors and lie in
$\Omega_{a_0}$ by \eqref{eq:directional-gradient-bound} and $(36/5)r_0=a_0$.
Fix a great circle $C_0$ and let $d\mu$ be Haar probability on $SO(4)$.
Rotation invariance and Fubini give
\[
 \frac{\sigma(\Omega_{a_0})}{|S^3|}
 =\int_{SO(4)}\frac{\mathcal H^1(QC_0\cap\Omega_{a_0})}{2\pi}\,d\mu(Q).
\]
For each $u\in C_0$, $Qu$ is uniform on $S^3$. The integrand is at least
$4r_0/(2\pi)$, so
\begin{equation}\label{eq:oct7-small-trace-measure}
 \sigma(\Omega_{a_0})\ge |S^3|\frac{4r_0}{2\pi}=4\pi r_0.
\end{equation}

\emph{Pointwise curvature deficit.}
For any three eigenvalues in $[-1/2,1/2]$,
\[
 \|A\|_F^2\le\frac12+(\operatorname{tr}A)^2.
\]
To verify it, maximize
$\sum\lambda_i^2-(\sum\lambda_i)^2=-2\sum_{i<j}\lambda_i\lambda_j$
on the cube; it is affine in each coordinate separately and its vertex
maximum is $1/2$.
Choose $b_0=27/100$. By Chebyshev's inequality,
$|\operatorname{tr}A_R|\le b_0$ outside a set of measure at most $Z/b_0^2$.
On the remaining portion of $\Omega_{a_0}$,
\[
 \frac34-\|A\|_F^2\ge
 \delta_0:=\frac14-(a_0+b_0)^2=\frac{19}{400}.
\]
The deficit is nonnegative everywhere, so integration yields
\[
 D_{\mathrm{curv}}+CZ\ge \delta_0\sigma(\Omega_{a_0}),\qquad
 C=\frac{\delta_0}{b_0^2}=\frac{475}{729}.
\]

\emph{Combination.}
These rational choices obey $(5/224)/C=729/21280<1/28$.
Combining this inequality with \eqref{eq:oct7-area-two-deficits} and
\eqref{eq:oct7-small-trace-measure} gives
\[
 S_3(K)-\frac{11\pi^2}{56}
 \ge\frac{5}{224C}(D_{\mathrm{curv}}+CZ)
 \ge\frac{5b_0^2}{224}(4\pi r_0)=\frac{729\pi}{4480000}=\varepsilon_S.
\]
The smoothing argument above extends the area estimate to every
body of constant width one. Divide it by $2\pi^2$ and apply
Proposition~\ref{prop:area-volume-conversion}
to obtain \eqref{eq:oct7-effective-volume-lower}.
\end{proof}

\begin{remark}[The spectral gap]
The constant in \eqref{eq:oct7-effective-volume-lower} is
$0.1934292450151786\ldots$. The area gap is explicit and uses the
fixed thresholds $a_0=9/50$ and $b_0=27/100$. Its proof is independent
of three-dimensional volume estimates.
\end{remark}

\subsection{A stronger bound from three-dimensional projections}
\label{subsec:projection-lower}
We use Jiang's three-dimensional theorem \cite[Theorem~1.1]{Jiang2026},
which gives a volume lower bound of $1651/4000$ for bodies of width one.
In dimension four, projecting and applying Cauchy's area formula turns
this input into an area estimate for Proposition~\ref{prop:area-volume-conversion}.

\begin{corollary}[Projection bound using Jiang's theorem]\label{cor:projection-lower}
Every convex body $K\subset\mathbb R^4$ of constant width one satisfies
\begin{equation}\label{eq:projection-volume-lower}
 \Vol_4(K)\ge L_{\rm proj}
 :=\frac1{32}\left(\frac{4953}{16000}
      +\sqrt{\left(\frac{4953}{16000}\right)^2
                     +\frac{14859\pi}{10000}}\right)^2
 >0.19409618 .
\end{equation}
\end{corollary}
\begin{proof}
Let $E\subset\R^4$ be any three-dimensional linear subspace.
Orthogonal projection preserves the support function in directions
belonging to $E$:
$h_{K|E}(u)=h_K(u)$ for $u\in E\cap S^3$. Hence $K|E$ has constant width
one, so Jiang's theorem gives $\Vol_3(K|E)\ge1651/4000$.
Cauchy's surface-area formula \cite[Section~1]{HugSchneider2024}, with
ordinary spherical measure, reads
\[
 S_3(K)=\frac1{\kappa_3}\int_{S^3}\Vol_3(K|u^\perp)\,d\sigma(u),
 \qquad \kappa_3=\frac{4\pi}{3}.
\]
Since $|S^3|=2\pi^2$, we get
$S_3(K)\ge(3\pi/2)(1651/4000)=4953\pi/8000$. Apply
\eqref{eq:area-volume-conversion} with
$\alpha\ge4953/(16000\pi)$ to obtain \eqref{eq:projection-volume-lower}.
\end{proof}
The exact constant is $L_{\rm proj}=0.1940961868025864\ldots$.
The strict decimals in this section can be checked by rational
enclosures of $\pi$ and square roots using the ancillary file
\nolinkurl{anc/verify_analytic_lower_bounds.py}. The volume
inequalities follow from the analytic estimates above.

\section{Concluding remarks}
Theorem~\ref{thm:descent-journal} gives symmetric descent from $U_4^{(1)}$.
Prymak's extension in Appendix~\ref{app:higher-descent} covers each fixed
$n\ge4$. The bounds in Section~\ref{sec:lower-bound} leave a gap to
$\Vol_4(U_4^{(1)})\approx0.221836$, certified in the companion comparison
of explicit four-dimensional constructions \cite[equation~(1.4)]{WangComparison}.

For a width-one body $K\subset\R^n$ of circumradius $R$, with $n\ge2$, put
$\omega_{n-1}=|S^{n-1}|$ and $v=n\Vol_n(K)/\omega_{n-1}=\mathbb E[\rho^n]$,
with $\rho$ measured from the circumcenter. Jensen's inequality for
$2t/(1-R^2+t^{2/n})$ gives
\[
 \frac{S_{n-1}(K)}{\omega_{n-1}}
 \le\frac{2v}{1-R^2+v^{2/n}}.
\]
Jung's theorem gives $1-R^2\ge(n+2)/(2(n+1))$.

Let $V_4^*$ be the infimum of the volumes of width-one convex bodies in
$\R^4$. A separate note \cite{WangVolumeBounds} reports the computer-assisted
bound $V_4^*>0.199775$ using enclosing-ball contacts, harmonics, and rational
interval certificates. Its proof and certificates await full human review.

For bodies of volume at most $0.20$, the note reports alignment of the
cubic support harmonic with five balanced contacts and
$\|h-h_G\|_\infty>0.01416$ for the support $h$ and its regular-simplex
rotational average $h_G$. In the note's uniform-margin ball-mixing class,
reaching volume $0.22$ from above requires cubic energy above $0.19270$
at the auxiliary endpoint.

\begin{conjecture}[Volume threshold]
$V_4^*\ge0.22$.
\end{conjecture}

The note also reports volumes below $0.22183635379742$ and further descent
after symmetry breaking.

\begin{conjecture}[Descent from $U_4^{(1)}$]
The endpoints of finite chains of admissible
affine steps with strictly decreasing volume from $U_4^{(1)}$ include a
minimizing sequence. Each chain starts with the symmetric descent in
Theorem~\ref{thm:descent-journal}, and later steps may break symmetry.
\end{conjecture}

\appendix
\section{Prymak's higher-dimensional symmetric descent}
\label{app:higher-descent}

This appendix adapts the AI-assisted higher-dimensional construction and
descent theorem communicated by Andriy Prymak in his manuscript
\cite[Theorem~18]{PrymakDescent}. Section~4 describes the author's original
four-dimensional idea and its subsequent development.

\begin{theorem}[Prymak's symmetric descent theorem]
\label{thm:appendix-Un}
For every fixed $n\ge4$, the width-one body $U_n^{(1)}$ admits
$S_{n+1}$-invariant bodies $K_{\delta,t}$ of constant width one with
\[
 h_{\delta,t}=h+t\left[\varphi_\delta+
                   \delta^5\left(\tfrac12-h\right)\right],
 \qquad h=h_{U_n^{(1)}},
\]
such that, for sufficiently small $\delta>0$ and then sufficiently small
$t>0$, the displayed function is their support function and
\[
 \Vol_n(K_{\delta,t})<\Vol_n(U_n^{(1)}).
\]
In particular, $U_n^{(1)}$ is not a local volume minimizer even in the
$S_{n+1}$-invariant class. The admissible parameter ranges may depend on $n$.
\end{theorem}

\subsection{Notation and the dimension-independent feasibility step}
Fix $n\ge4$, put $N=n+1$ and $\ell=n-1$, and use the Euclidean space
\[
 H_n=\{x\in\R^N:\textstyle\sum_i x_i=0\},\qquad S(H_n)\simeq S^{n-1}.
\]
In this appendix all sphere derivatives and determinants act on
$T_uS(H_n)$. Write $Q_f=\nabla^2f+fI$ and use $A_h=Q_h$ for the
support curvature operator, as in the main text.
We use the following sufficient form of Prymak's endpoint criterion.

\begin{proposition}[Strictification on finitely many pieces]
\label{prop:appendix-strict}
Let $h$ be a $C^{1,1}$ support function of width one, and let $\varphi$
be odd and $C^{1,1}$. Suppose $A_h$ and $B=Q_\varphi$ have continuous
one-sided extensions to finitely many compact piece closures covering
the sphere up to a null set. Assume, for every such extension,
\[
 B|_{\ker A_h}\succeq0,\qquad B|_{\ker(I-A_h)}\preceq0.
\]
For each $\varepsilon>0$, the function
$h+t[\varphi+\varepsilon(1/2-h)]$ is a width-one support function
for all sufficiently small $t\ge0$. If
$\int\varphi\det A_h\,d\sigma<0$, $\varepsilon$ can be chosen so that
these bodies have smaller volume for sufficiently small $t>0$.
\end{proposition}
\begin{proof}
The added curvature matrix is
$C=B+\varepsilon(\tfrac12I-A_h)$. On $\ker A_h$ it is at least
$\varepsilon I/2$, and on $\ker(I-A_h)$ it is at most
$-\varepsilon I/2$. Lemma~\ref{lem:matrix-strict-v3} is a
finite-dimensional matrix statement, valid in every matrix size.
Apply it on finitely many compact patches with orthonormal tangent
frames, retaining each one-sided value, and take the minimum of the
resulting positive times. Thus $0\preceq A_h+tC\preceq I$ almost
everywhere. Oddness preserves width, and the $C^{1,1}$ support-function
criterion used in Theorem~\ref{thm:descent-journal} gives global convexity.
The first variation is
$\int\varphi\det A_h\,d\sigma+
\varepsilon\int(1/2-h)\det A_h\,d\sigma$, so its sign remains
negative for sufficiently small $\varepsilon>0$.
\end{proof}

\subsection{Support branches, leaves, and curvature spectrum}
The width-one homogeneous support function from \cite{ABPR2025} is
\begin{equation}\label{eq:app-support}
 \widehat h(x)=
 \begin{cases}
 \|x_+\|/\sqrt2,&\|x_+\|\ge\|x_-\|,\\
 \|x\|-\|x_-\|/\sqrt2,&\|x_+\|\le\|x_-\|.
 \end{cases}
\end{equation}
Let $\mathcal D_n$ be the first branch on $S(H_n)$. On an open sign
cell with positive index set $P$ and $k=|P|$, put
\[
 r=\|x_+\|,\quad p=x_+/r,\quad q=x_-/r,\quad
 x=r(p-q),\quad m=\sum p_i=\sum q_i.
\]
Vectors are extended by zero outside their respective sign classes.
Here $\|p\|=1$, $\|q\|\le1$, and on the sphere
$r=(1+\|q\|^2)^{-1/2}\ge1/\sqrt2$. Only $1\le k\le N-2$
occur in the first-branch interior: if only one coordinate were negative,
its magnitude would be the sum, and strictly exceed the norm, of the
positive coordinates.

For $v,w\in H_n$, direct differentiation gives
\begin{equation}\label{eq:app-Hessian}
 D^2\widehat h(x)[v,w]
 =\frac{\langle v_P,w_P\rangle-
                \langle p,v_P\rangle\langle p,w_P\rangle}{\sqrt2 r}.
\end{equation}
Its kernel consists of the radial direction and negative-coordinate
zero-sum directions. The same radial kernel is annihilated by the
Hessian of every one-homogeneous perturbation. Consequently lower-endpoint
tests reduce to convexity on the affine $q$-sections with $p,r,m$ fixed.
If the negative class has $s=N-k$ coordinates, these sections satisfy
\begin{equation}\label{eq:app-leaf}
 q=\frac m s\mathbf1_s+z,\qquad
 \sum z_i=0,\qquad \|z\|^2\le1-\frac{m^2}{s},\qquad q_i\ge0.
\end{equation}
For $k=2$, $s=\ell\ge3$ and there is a nonempty relative interior at
$m=\sqrt2$; for $k=\ell$, $s=2$ and the section shrinks to a point.
These are the two cell types used in the construction.

For $k\ge2$ the eigenvalues of $A_h$ are
\begin{equation}\label{eq:app-spectrum}
 \underbrace{0,\ldots,0}_{N-k-1},\quad
 \underbrace{\lambda_0,\ldots,\lambda_0}_{k-2},\quad
 \lambda_*(k),\qquad
 \lambda_0=\frac{\sqrt{1+\|q\|^2}}{\sqrt2},\quad
 \lambda_*(k)=\frac{N-k+m^2}{N}\lambda_0.
\end{equation}
Here is a direct compression calculation. Set $\Pi=I-p\otimes p$
on $\R^P$ and let $\pi_P:H_n\to\R^P$ be restriction to $P$.
Then $\pi_P\pi_P^*=I-\mathbf1_k\otimes\mathbf1_k/N$.
The nonzero spectrum of $\pi_P^*\Pi\pi_P$ equals that of
\[
 \Pi\pi_P\pi_P^*\Pi
 =\Pi-\frac1N(\Pi\mathbf1_k)\otimes(\Pi\mathbf1_k),
 \qquad \|\Pi\mathbf1_k\|^2=k-m^2.
\]
On $p^\perp$ this has eigenvalues $1$ ($k-2$ times) and
$(N-k+m^2)/N$; if $\Pi\mathbf1_k=0$ these coincide.
The radial zero eigenvector removes one zero on restriction to the
sphere, proving \eqref{eq:app-spectrum}. For $k=1$, $A_h=0$.
In particular $\det A_h=0$ almost everywhere on $\mathcal D_n$.
Antipodal pairing in the first-variation formula therefore gives
\begin{equation}\label{eq:app-first-var}
 \delta V_h(\varphi)=-\int_{\mathcal D_n}
               \varphi\det(I-A_h)\,d\sigma
 \quad\text{for odd }\varphi.
\end{equation}

\subsection{The dimension-dependent threshold and the coupled cap}
For $s\ge2$ and $1<m\le\sqrt2$, define
\[
 a_s(m)=\frac{m+\sqrt{(s-1)(s-m^2)}}s.
\]
This is the maximum coordinate of a nonnegative $s$-vector with sum
$m$ and squared norm at most one: fixing that coordinate to be $a$,
the least possible squared norm is $a^2+(m-a)^2/(s-1)$.
Solving its equality with one gives the displayed upper root.
For fixed $m>1$, $a_s(m)$ increases strictly with $s$, while each
$a_s(m)$ decreases with $m$ in this interval. Thus one may choose
\begin{equation}\label{eq:app-threshold}
 c_n=\tfrac12\bigl(a_{\ell-1}(\sqrt2)+a_\ell(\sqrt2)\bigr),
 \quad m_0=\sqrt2-\delta>1,\quad
 a_{\ell-1}(m_0)<c_n<a_\ell(\sqrt2)
\end{equation}
for every sufficiently small $\delta>0$. In dimension four the
threshold $4/5$ of Section~4 also lies in the required open interval;
the midpoint choice is a convenient general rule, not a requirement
that the four-dimensional formula be changed.

With $\delta$ fixed, abbreviate
\begin{align}
 \chi(m)&=(m-m_0)_+^4,& F(y)&=\sum_i(y_i-c_n)_+^4,
 \label{eq:app-cutoff}\\
 \Gamma(p)&=\tfrac12\{m\chi'(m)F(p)
              +\chi(m)[p\cdot\nabla F(p)-F(p)]\},&m&=\sum p_i.
 \label{eq:app-Gamma}
\end{align}
The formula for $F$ applies to either sign class (or its zero extension).
It is convex, and
$y\cdot\nabla F(y)-F(y)=\sum_i(y_i-c_n)_+^3(3y_i+c_n)\ge0$
for $y_i\ge0$, so $\Gamma\ge0$.
On the first branch set
\begin{equation}\label{eq:app-G}
 G_\delta(r(p-q))=
 \begin{cases}
 r\chi(m)F(q),&k=2,\\
 r[-\chi(m)F(p)+\Gamma(p)(\|q\|^2-1)],&k=\ell,\\
 0,&k\notin\{2,\ell\},
 \end{cases}
 \qquad \varphi_\delta=G_\delta|_{S(H_n)}.
\end{equation}
Extend by $G_\delta(-x)=-G_\delta(x)$ to the other branch.
Since $\ell\ge3$, the two nonzero cases are distinct.

At a coordinate boundary reducing the number of coordinates in $q$
from $\ell$ to $\ell-1$ on a $k=2$ cell, or in $p$ from $\ell$ to
$\ell-1$ on a $k=\ell$ cell, every relevant coordinate is at most
$a_{\ell-1}(m_0)<c_n$. Hence $F$ and all its derivatives vanish in
a neighborhood of the active part of that boundary. At a
$2\leftrightarrow1$ boundary $m=1$; at an
$\ell\leftrightarrow(\ell+1)$ boundary the single remaining negative
coordinate and $\|q\|\le1$ force $m\le1$.
Both lie outside the active cutoff. Other coordinate interfaces join
zero formulas. This also covers intersections of coordinate interfaces.

\subsection{Matching and one-sided regularity}
The matching calculation of Section~\ref{subsec:matching-v3} is
independent of the number of negative coordinates. To see this explicitly,
write $y=x_+$, $z=x_-$ at a $2+\ell$ interface, with
$r=\|y\|$, $R=\|z\|$ and $S=\sum y_i=\sum z_i$.
For fixed $S,z$ put $\Psi(\rho)=\rho\chi(S/\rho)F(z/\rho)$.
The two formulas are
\[
 \Psi(r),\qquad
 J=\Psi(R)-\Gamma(z/R)(r^2/R-R).
\]
On $r=R$ their values agree, and
\[
 \Psi'(R)=-2\Gamma(z/R),\qquad d(r^2/R-R)=2(dr-dR).
\]
The $S,z$ differential terms agree; derivatives of $\Gamma$ multiply
a vanishing factor. Thus $dJ=d\Psi(r)$, which proves full $C^1$
matching, including the endpoint by continuity. Branch interfaces not
of type $2+\ell$ have zero formulas on both sides.

Partition by signs, support branches, and cutoff and hinge thresholds.
There are finitely many pieces: these sets are semialgebraic and have
finitely many connected components. Retain each formula separately on
its compact closure. The normalization $r\ge1/\sqrt2$ keeps all
denominators away from zero; positive-part fourth powers are $C^3$.
The piecewise Hessians are bounded, and the matching and coordinate
inactivity prove $G_\delta\in C^{1,1}_{\rm loc}(H_n\setminus\{0\})$.
Both $A_h$ and $B=Q_{\varphi_\delta}$ have continuous one-sided
extensions on these closures. The function is odd and $S_N$-invariant.

\subsection{Endpoint inequalities, including the closures}
On a fixed affine leaf, differentiation with respect to the actual
negative-coordinate vector gives
\[
 D^2G_\delta(x)[v,v]=
 \begin{cases}
 \chi(m)D^2F(q)[v_{P^c},v_{P^c}]/r,&k=2,\\
 2\Gamma(p)\|v_{P^c}\|^2/r,&k=\ell,
 \end{cases}
\]
where $v_P=0$ and $\sum_{i\in P^c}v_i=0$.
Both are nonnegative. Subtracting a radial vector from a general
homogeneous null vector reduces it to this case, proving
$B|_{\ker A_h}\succeq0$.

On $k=2$ cells the only nonzero radius is
$\lambda_*(2)=(\ell+m^2)\sqrt{1+\|q\|^2}/(N\sqrt2)$.
It reaches one only at $m=\sqrt2$, $\|q\|=1$.
There the upper eigenspace is the positive two-coordinate zero-sum line.
For $w$ on this line, $r'(0)=0$ and $r''(0)=\|w\|^2/r$ along $x+tw$;
the negative vector is fixed. Hence
\begin{equation}\label{eq:app-upper2}
 D^2G_\delta(x)[w,w]=-2\Gamma(q)\|w\|^2/r\le0.
\end{equation}
On $k=\ell$ cells, $m\le\sqrt2$ since $q$ has two coordinates.
Thus $\lambda_*(\ell)\le4/N<1$, and only $\lambda_0$ can reach
one, precisely at $\|q\|=1$. Its eigenspace has dimension $n-3$ and
consists of vectors $w$ supported on $P$ with $p\cdot w=\sum_i w_i=0$.
Differentiating \eqref{eq:app-G}, the coefficient of $\|w\|^2/r$ is
\[
 -\chi F+m\chi'F+\chi p\cdot\nabla F-2\Gamma=0.
\]
The remaining term is
\begin{equation}\label{eq:app-upperell}
 D^2G_\delta(x)[w,w]=-\chi(m)D^2F(p)[w,w]/r\le0.
\end{equation}

These calculations also check newly saturated upper eigenspaces on
mixed branch closures. There are no new lower null directions on a
fixed first-branch mixed-cell closure: \eqref{eq:app-spectrum} keeps
every positive eigenvalue bounded away from zero. The existing lower
forms extend continuously. Near coordinate interfaces $G_\delta=0$;
at cutoff and hinge thresholds the newly activated terms and their
derivatives through order two vanish. Thus their intersections introduce
no additional unchecked endpoint forms. On zero cells $B=0$.
Finally $A_h(-u)=I-A_h(u)$ and $B(-u)=-B(u)$ exchange the endpoints.
Both endpoint inequalities hold for every one-sided piece closure,
as required by Proposition~\ref{prop:appendix-strict}.

\subsection{Dimension-dependent comparison of the volume contributions}
Let $I_{2,\delta}$ and $I_{\ell,\delta}$ be the contributions to
$\int_{\mathcal D_n}\varphi_\delta\det(I-A_h)\,d\sigma$ from the two
nonzero cell types. We establish, with constants depending on fixed $n$,
\begin{equation}\label{eq:app-orders}
 I_{2,\delta}\ge c_{+,n}\delta^{9/2},\qquad
 |I_{\ell,\delta}|\le C_{-,n}\delta^{n+5/2}.
\end{equation}
For clarity the spherical density can be computed in all dimensions.
If there are $s=N-k$ negative coordinates, use
$q=(m/s)\mathbf1_s+z$, $\sum z_i=0$, and let $d\sigma_{k-1}(p)$
and $dz$ denote their ordinary induced measures. Then
\begin{equation}\label{eq:app-jacobian}
 d\sigma(u)=\sqrt{\frac Ns}\,
 (1+\|q\|^2)^{-n/2}\,d\sigma_{k-1}(p)\,dz,
 \qquad u=\frac{p-q}{\sqrt{1+\|q\|^2}}.
\end{equation}
Indeed, parameterize $H_n$ by $a\in\R^k$ and $z_0\in\mathbf1_s^\perp$
as $x=(a,-(\sum a_i)\mathbf1_s/s-z_0)$.
The Gram determinant is $\det(I+\mathbf1_k\otimes\mathbf1_k/s)=N/s$.
Writing $a=rp$, $z_0=rz$ gives volume density
$\sqrt{N/s}\,r^{n-1}dr\,d\sigma_{k-1}(p)\,dz$.
Comparison with polar coordinates of radius
$\rho=r\sqrt{1+\|q\|^2}$ proves \eqref{eq:app-jacobian}.

For $k=2$, write $p=(\cos\theta,\sin\theta)$, so
$m=\sqrt2\cos(\theta-\pi/4)$. The interval
$m\ge\sqrt2-\delta/2$ has angular length comparable to
$\sqrt\delta$, and $\chi\ge(\delta/2)^4$ there. Choose
$\alpha\in(c_n,a_\ell(\sqrt2))$ and
\[
 q_*(m)=\left(\alpha,
       \frac{m-\alpha}{\ell-1},\ldots,
       \frac{m-\alpha}{\ell-1}\right).
\]
At $m=\sqrt2$ this has strictly positive coordinates and norm less
than one. A fixed small ball in the affine sum hyperplane, translated
with $m$, therefore stays in $\|q\|<1$ and has
$F(q)$ bounded below by a positive constant.
On this ball $r$, \eqref{eq:app-jacobian}, and $\det(I-A_h)$ are also
bounded below. Its $(\ell-1)$-dimensional measure does not shrink.
This proves the first inequality of \eqref{eq:app-orders}.

For $k=\ell$, set
\[
 q=(m/2+d,m/2-d),\quad
 |d|\le D_m=\tfrac12\sqrt{2-m^2},\quad
 a=m-m_0,\quad b=\sqrt2-m,\quad a+b=\delta.
\]
Then $1-\|q\|^2=2(D_m^2-d^2)$ and $D_m^2\asymp b$.
Uniformly on the cap, $\chi=a^4$, $\Gamma=O(a^3)$, whence
\[
 |G_\delta|\le C[a^4+a^3(D_m^2-d^2)].
\]
The factor $1-\lambda_0$ occurs $n-3$ times in $\det(I-A_h)$.
Since $1-\lambda_0\le C(D_m^2-d^2)$ and
$1-\lambda_*(\ell)$ is bounded away from zero,
\[
 \det(I-A_h)\le C(D_m^2-d^2)^{n-3}.
\]
Coarea for $p\mapsto m=\sum p_i$ on $S^{\ell-1}$ has
$|\nabla m|=\sqrt{\ell-m^2}\ge\sqrt{\ell-2}>0$ here.
Its level sets are portions of $(\ell-2)$-spheres with uniformly bounded
measure. Together with \eqref{eq:app-jacobian} (and $dz=\sqrt2\,dd$)
this bounds the remaining density independently of small $\delta$.
Using
$\int_{-D_m}^{D_m}(D_m^2-d^2)^j\,dd=C_jD_m^{2j+1}$ yields
\begin{align*}
 |I_{\ell,\delta}|
 &\le C\int_0^\delta
 \left[a^4(\delta-a)^{n-5/2}
       +a^3(\delta-a)^{n-3/2}\right]da\\
 &\le C_{-,n}\delta^{n+5/2}.
\end{align*}
The finite number of sign cells only changes the constants.
The loss-to-gain ratio is $O(\delta^{n-2})$; for $n=4$ this
recovers the $O(\delta^2)$ comparison in the main text.

\subsection{Completion of the theorem and its scope}
By \eqref{eq:app-first-var} and \eqref{eq:app-orders},
\[
 \delta V_h(\varphi_\delta)
 \le-c_{+,n}\delta^{9/2}+C_{-,n}\delta^{n+5/2}<0
\]
for sufficiently small $\delta$. Define
$\psi_\delta=\varphi_\delta+\delta^5(1/2-h)$.
The ball term changes the first variation by $O(\delta^5)$, which
is smaller than the favorable $\delta^{9/2}$ term. It supplies strict
endpoint margins $\delta^5/2$ on all piece closures.
Proposition~\ref{prop:appendix-strict} gives a common positive time
for $h+t\psi_\delta$ to be a width-one support function. All formulas
are permutation invariant. The first-variation expansion then gives
strict volume descent and proves Theorem~\ref{thm:appendix-Un}.

This is a theorem for each fixed dimension, not a dimension-uniform
estimate for the allowed times or volume gain. It neither supplies an
optimized numerical body nor identifies a global minimizer. It also
does not prove nonminimality for $U_3$ or for either Meissner body:
when $n=3$, $\ell=2$, the two cell types in \eqref{eq:app-G} coincide
and the threshold separation in \eqref{eq:app-threshold} is unavailable.
The general endpoint criterion and the other applications in
\cite{PrymakDescent} have independent scope and are not asserted here
as new results of the present author.

\paragraph{Acknowledgments.} The author thanks Mitacs for supporting the
2026 Globalink Research Internship at the University of Manitoba and
Andriy Prymak for his supervision, mathematical contributions, and guidance.

\end{document}